\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Recovering multiplication from Abel transitions via invariant sets and difference relations},pdfauthor={Etsuo Kato}}
\newcommand{\tightlist}{\setlength{\itemsep}{3pt}\setlength{\parskip}{0pt}}
\newcommand{\statement}[1]{\par\medskip\noindent\textbf{#1}\enspace\ignorespaces}
\begin{document}
\renewcommand{\labelitemi}{\(\bullet\)}
\renewcommand{\S}{\ensuremath{\mathsection}}
\begin{center}
{\LARGE\bfseries Recovering multiplication from Abel transitions\\[4pt]
via invariant sets and difference relations\par}
\medskip
{\large Etsuo Kato}\par
\smallskip
31 December 2026
\end{center}
\begin{abstract}
For two increasing real analytic Abel coordinates of different exponential maps, a definable change of time acts as a fixed translation in the unknown inverse coordinate. We show that any definable solution of its additive equation suffices for exact recovery, with no regularity or normalization assumption. A solution with nonconstant periodic error already yields ordinary multiplication. We characterize multiplication by eventual invariant sets and present the field induced after naming the inverse coordinate. More precisely, multiplication is equivalent to the conjunction of solvability and definability of the numerical integers in a real field expanded by two equality-of-difference relations and one compact change of coordinate. Whether every such pair satisfies both conditions, and hence whether multiplication can always be recovered, remains open.

\end{abstract}

\section{Setting and main result}

Let \(I=(c,\infty)\) be a common invariant ray for \(E_p(x)=e^x-p\) and \(E_q(x)=e^x-q\) with \(p\ne q\). Let \(A,B\) be real analytic on a neighborhood of \([c,\infty)\) with positive derivatives on \(I\) and \[
A(E_p(x))=A(x)+1,\qquad B(E_q(x))=B(x)+1\qquad (x\in I).
\] Write \(X=B^{-1}\), \(H=A\circ X\) on \(B(I)\) and \(\mathcal M=(\mathbb R,<,+,H)\). Only the graph of the partial function \(H\) is named. The endpoint values \(A(c),B(c)\) are finite. Iterating the equations shows that both ranges are unbounded above, so they are open right rays. Definability allows parameters. We distinguish the time line of \(\mathcal M\) from the interpreted numerical real exponential field \(K\) of \cite[Lemma 1 and Theorem 2]{G3}. All statements about numerical values in \(K\) use the external slope identification. An equation on a tail need only hold for all sufficiently large arguments.

We use the following inputs.

\begin{itemize}
\tightlist
\item
  By \cite[Theorem 6.6]{T}, as applied in \cite[\S~1]{G} and \cite[\S~1]{G3}, \(H(t)=t+P(t)+o(1)\) with a continuous one-periodic \(P\) that is nowhere real analytic because \(p\ne q\). In particular \(P\) is nonconstant. The time integers are definable by \cite[Proposition 1.2]{G}.
\item
  \cite[Theorem 3]{G3} supplies definable maps \(U,Y\) to \(K\) with \(U=X+o(1)\) and \(Y\) an increasing homeomorphism between tails.
\item
  \cite[Theorem 7]{G3} gives the numerical constants \(p,q\) and a time map \(T(t)=H^{-1}(H(t-1)+1)\) satisfying \(X(Tt)=X(t)+q-p\). Put \(a=|q-p|\) and choose \(R=T\) or \(T^{-1}\) so that \[
  X(Rt)=X(t)+a.
  \] The chosen map is increasing and exceeds the identity on a tail.
\item
  \cite[Proposition 4]{G3} identifies ordinary time multiplication with definability of \(\mathbb Z_K\), and also with the existence of a definable dense and codense subset of a field interval. \cite[Corollary 10]{G3} gives exact recovery of \(X\) under multiplication. The dense and codense implication uses the open-core input discussed in \cite[\S~4]{G3}.
\end{itemize}

Let \(\mathsf M\) denote definability of ordinary time multiplication, \(\mathsf X\) definability of \(X\) into \(K\) on a tail, and \(\mathsf S\) existence of a definable \(K\)-valued solution on a tail of \[
V(Rt)=V(t)+a. \tag{1.1}
\] Let \(\mathsf S_*\) mean that such a solution exists for which \(V-U\) has no finite limit. Let \(\mathsf Z_{\mathcal F}\) mean definability of the numerical integers in the field presentation of \S~4.

\statement{Theorem A.} In the above setting, \[
\mathsf X\iff\mathsf S,\qquad
\mathsf M\iff\mathsf S_*\iff(\mathsf S\land\mathsf Z_{\mathcal F}).
\] If multiplication fails, every definable solution of (1.1) agrees on a tail with \(X\) plus a constant.

Theorem 2.2 proves \(\mathsf X\iff\mathsf S\) and \(\mathsf M\iff\mathsf S_*\). Section 5 proves \(\mathsf M\iff(\mathsf S\land\mathsf Z_{\mathcal F})\). It remains open whether every pair admits a definable solution and whether every associated field presentation defines the integers.

\textbf{Dependency on \cite{HW2}.} The implications from \(\mathsf X\) to \(\mathsf S\) and from \(\mathsf M\) to both other conditions use no open-core theorem. In the other directions and the rigidity assertion we use \cite[Theorem A]{HW2} only if the closure of the graph of a nonconstant periodic error is invariant under all horizontal translations. Such an error is discontinuous everywhere. The restricted versions in Theorem 2.2 and Corollary 2.3 avoid \cite{HW2}.

The first equivalence dispenses with the boundary condition in \S~3. The substantive input for the last equivalence is the field presentation in Theorem 5.1. The induced structure on \(K\) means all relations on its finite powers definable in \(\mathcal M\), including quantification over times. In particular we do not identify a time with its numerical value by a definable map.

Section 2 proves the solution criterion and gives a set-theoretic formulation. In particular, multiplication is equivalent to the existence of a definable set whose membership is eventually preserved by \(R\) and whose two membership values occur arbitrarily late. Section 3 isolates the normalization issue. Sections 4 and 5 compute the induced field after naming \(X\) and complete Theorem A. Section 6 separates the two remaining existence questions. Two companion studies address uniform level bounds for translated profiles and sparse interpolation of Abel transitions, respectively. No result from either study is used here.

\subsection{Inputs and dependencies}

For clarity, \cite[Lemma 1]{G3} uses germs \[
G_{b,b'}(\xi)=H(b+\xi)-H(b)-H(b'+\xi)+H(b')
\] with anchors in a bounded interval where \(H''\) has strict constant sign. The slopes of \(G_{b,b'}\circ G_{u,z}^{-1}\), \(u\ne z\), represent all numerical reals since the numerator and denominator slopes range over a neighborhood of zero. Equality of slopes is the quotient relation. For a fixed anchor \(b\) there put \[
\Phi(\xi)=|H'(b+\xi)-H'(b)|,\quad D_0(t)=|H(t+1)-H(t)-1|,
\] \[
Y(t)=-\log_K\Phi(D_0(t)),\qquad U(t)=Y(t)-Y(t-1).
\] The slope and limit interpretations, the field exponential and the approximation estimates are those of \cite[\S\S~2--3]{G3}. The translation identity also follows immediately from \(H(Tt)=A(E_p(X(t-1)))\) and \(X(t)=E_q(X(t-1))\) by injectivity.

We distinguish two transfer arguments.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Integer transfer.} With time integers available, \(\mathsf M\) holds if and only if \(\mathbb Z_K\) is definable, in the sense of \cite[Proposition 4, (1)--(2)]{G3}. In the forward direction use slopes of scalar multiplications. In reverse, numerical rationals in a slope interval pull back to a dense set with a definable ordering of type \(\omega\), to which \cite[Proposition 1.2]{G} applies. Neither this equivalence nor \cite[Corollary 10]{G3} uses \cite{HW2}.
\item
  \textbf{Density transfer.} A definable time set dense and codense in an interval implies \(\mathsf M\) by \cite[Theorem 7.1]{G}. Here is a direct check of the open-core hypothesis. For a late \(t_*\) use \(Y(t_*+t)-Y(t_*)\) for \(t\ge0\) and odd reflection to obtain a definable homeomorphism \(\psi\) from time onto \(K\). Expand the numerical real field by the \(\psi\)-images of the graphs of addition and \(H\). They are locally closed, since addition is continuous and \(H\) is continuous on an open domain. Each locally closed predicate is an intersection of an open set and a closed set definable in the expansion, so the expansion is interdefinable with its open core. The image of the time set is definable there. By \cite[Theorem A]{HW2}, absence of numerical integers would force each unary definable set to have nonempty interior or be nowhere dense. Restricting to the image interval contradicts this. All relations of this expansion are definable on \(K\) in \(\mathcal M\) via \(\psi\). Apply integer transfer.
\end{enumerate}

Thus only the full-period branch of Lemma 2.1 needs \cite{HW2} in the solution argument. This affects the unrestricted implications \(\mathsf S\Rightarrow\mathsf X\), \(\mathsf S_*\Rightarrow\mathsf M\), the rigidity assertion, and the reverse implication from \(\mathsf S\land\mathsf Z_{\mathcal F}\). Corollary 2.3 specifies the analogous exception for sets. We also use \cite{HW2} separately in \S~6.

\subsection{Relation to earlier tests}

The continuous period argument in \cite[\S\S~1, 3, 5]{G} and the profile arguments in \cite{C} use observed asymptotic data. Here the horizontal coordinate itself is only approximated, and the periodic error can be arbitrary. The slow clocks of \cite[Theorem 11]{G2} have vanishing unit increments. Our set criterion instead uses exact eventual invariance under a variable displacement. The centralizer tests of \cite{G6} concern rational time dilations. Equation (1.1) transports a translation into the numerical field. The external periodic parametrization of its solutions is elementary. The question is what the definable observation of such an error forces.

For the same two equality-of-difference relations, \cite[Theorem 11 and Corollary 12(ii)]{R3} proves rigidity of nonconstant preserving maps. For vertical translates, after ordering the two parameters as there, the map is the identity on a tail and the corresponding parameters agree. Rigidity alone supplies no first-order formula. Lemma 4.1 constructs the relation matching two orbits in separate quotient groups. For a phase decomposition of mixed-base tetration under additional hypotheses see \cite{J}. Our input for general analytic coordinates is \cite{T}.

\section{Recovering periods from an approximate coordinate}

\statement{Lemma 2.1.} Let \(h:\mathbb R\to\mathbb R\) be any \(a\)-periodic function, \(a>0\). Suppose a definable field-valued \(W\) on a time tail satisfies \[
W(t)=h(X(t))+o(1).
\] If \(h\) is nonconstant then \(\mathsf M\) holds.

\noindent\emph{Proof.} Let \(\Gamma\) be the closure in the numerical plane of the graph of \(h\). This closed set is used externally. For \(s\in K\) impose the condition \(\mathrm{Inc}(s)\) given by \[
\forall\epsilon>0\ \exists t_0\ \forall t>t_0\ \exists u\quad
\bigl(|U(u)-U(t)-s|<\epsilon\ \land\ |W(u)-W(t)|<\epsilon\bigr).
\] Here \(\epsilon\) is numerical, \(t_0,t,u\) are times and \(u\) ranges over a fixed late ray where \(|U-X|\le1\) and the functions \(U,W,X\) are defined. In particular \(u\) necessarily tends to infinity as \(t\) does for fixed \(s,\epsilon\).

\textbf{Step 1.} We claim \(\mathrm{Inc}(s)\) is equivalent to \(\Gamma+(s,0)\subseteq\Gamma\). For a graph point \((x,h(x))\), take \(t_j=B(x+ja)\) for sufficiently large integers \(j\). For tolerance \(1/k\) choose \(j_k\ge k\) sufficiently large that \(t_{j_k}\) exceeds its threshold. A matching \(u_k\) satisfies \(X(u_k)>U(t_{j_k})+s-1/k-1\to\infty\). Use \(j=j_k,u=u_k\) below. Then \((X(u)-ja,h(X(u)))\) is a graph point arbitrarily close to \((x+s,h(x))\) by the two vanishing errors. Taking closures proves inclusion. Conversely, for late \(t\), inclusion gives a graph point \((z,h(z))\) within \(\epsilon/3\) in each coordinate of \((X(t)+s,h(X(t)))\). Since \(z>X(t)+s-\epsilon/3\), the threshold can be chosen uniformly for all such \(z\), and \(u=B(z)\) works by making both errors at \(t,u\) strictly less than \(\epsilon/3\). This argument uses no definable iteration or selection.

\textbf{Step 2.} The set of \(s\) satisfying \(\mathrm{Inc}(s)\) and \(\mathrm{Inc}(-s)\) is therefore the horizontal period group of \(\Gamma\). It is definable, closed by passage to limits in both inclusions, and contains \(a\mathbb Z\). If proper, it equals \(\delta\mathbb Z\) for some \(\delta>0\). Indeed arbitrarily small positive elements would give density, and otherwise the positive infimum belongs to the group and division with remainder gives the assertion. Dividing by \(\delta\) in \(K\) defines \(\mathbb Z_K\). Apply \cite[Proposition 4]{G3}.

\textbf{Step 3.} Suppose every horizontal shift preserves \(\Gamma\). Take two values \(r_1<r_2\) of \(h\). Both horizontal lines at these heights lie in \(\Gamma\). Set \(\mu=(r_1+r_2)/2\). On a late tail \(|W(t)-h(X(t))|<(r_2-r_1)/4\). Every open subinterval of this tail maps under the external homeomorphism \(X\) to an open interval. There \(h\) takes values arbitrarily close to each \(r_i\) by the closure assertion. Thus \(\{t:W(t)<\mu\}\) and its complement are both dense on the tail. Apply density transfer in \S~1.1.\nobreak\hfill\(\square\)

\textbf{One continuity point.} If \(h\) is continuous at \(x_0\), the fiber of \(\Gamma\) there is the singleton \(\{h(x_0)\}\). Full horizontal invariance would make all fibers this singleton. Thus Step 3 is unnecessary for nonconstant \(h\) with one continuity point.

\statement{Theorem 2.2.} Every definable solution of (1.1) either equals \(X+\beta\) on a tail or implies \(\mathsf M\) through Lemma 2.1. In the second case \(V-U\) has no finite limit. Conversely \(\mathsf M\) gives a solution of the second kind.

\noindent\emph{Proof.} Externally set \(h(x)=V(B(x))-x\) on a tail. Equation (1.1) gives \(h(x+a)=h(x)\) there, so extend periodically to the line. Now \(W=V-U=h(X)+o(1)\). If \(h\) is constant then \(V-U\) tends to that constant and subtraction recovers \(X\). Otherwise two distinct values persist along sequences \(x+ja\), so no finite limit exists. Lemma 2.1 gives multiplication and \cite[Corollary 10]{G3} gives \(X\). Conversely under \(\mathsf M\) both \(X\) and \(\mathbb Z_K\) are available. Use \[
V(t)=X(t)+\operatorname{dist}(X(t)/a,\mathbb Z_K),
\] where distance to the nearest integer is definable by minimization in \(K\). This satisfies (1.1) and has nonconstant periodic error. This witness is continuous. A continuity point of \(V\) interior to the ray where (1.1) holds gives a continuity point of \(h\) by composition with \(B\). Thus both solution equivalences hold independently of \cite{HW2} when existence is restricted to solutions with one such point. Taking \(V=X\) when \(\mathsf X\) holds completes the first two equivalences in Theorem A.\nobreak\hfill\(\square\)

\statement{Corollary 2.3 (invariant sets).} Multiplication is equivalent to the existence of a definable time set \(E\) with both \(E\) and its complement unbounded above and \[
\exists T_0\ \forall t>T_0\quad (t\in E\ \longleftrightarrow\ Rt\in E).
\] Here \(T_0\) lies in a ray on which \(R\) is defined, \(Rt>t\) and \(X(Rt)=X(t)+a\). The equivalence still holds without \cite{HW2} if membership must also be constant on some open subinterval of \((T_0,\infty)\).

\noindent\emph{Proof.} In the \(X\) coordinate the indicator extends periodically from the invariant ray, by shifting each argument forward by sufficiently many multiples of \(a\). Any two sufficiently large choices agree by repeated invariance. Both values occur arbitrarily late, so this extension is nonconstant. Apply Lemma 2.1 with \(W=\mathbf 1_E\). A constant interval supplies a continuity point. If the interval precedes an auxiliary cutoff, its forward images remain open intervals of constant membership and eventually pass that cutoff, since \(X(R^jt)=X(t)+ja\). Conversely under \(\mathsf M\) take \(E=\{t:X(t)/a\in\mathbb Z_K\}\) on a late ray. It has arbitrarily late points and open gaps, and adding one preserves integer membership.\nobreak\hfill\(\square\)

Equivalently, the extra condition requires that at least one of the set and its complement is not dense in the invariant ray. Only the case of two dense sets requires \cite{HW2} in this proof.

\section{The normalized solution and a quantitative estimate}

\statement{Proposition 3.1.} The following conditions are equivalent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(X\) is definable as a map into \(K\) on a tail.
\item
  A definable \(V\) satisfies \(V(Rt)=V(t)+a\) and \(V(t)-U(t)\) has a finite limit.
\item
  With \(d(t)=U(Rt)-U(t)-a\), a definable \(J\) satisfies \[
  J(t)-J(Rt)=d(t),\qquad J(t)\longrightarrow0.
  \]
\item
  The external sum \(\sum_{j\ge0}d(R^jt)\) is definable on a tail.
\end{enumerate}

The sum converges uniformly on a fixed late ray. The boundary equation in condition 3 has exactly one ordinary solution there, independently of definability.

\noindent\emph{Proof.} For 1 to 2 take \(V=X\). Under 2 subtract the limit from \(V-U\) to obtain \(J\). Put \(\eta=U-X\). For every positive integer \(N\), \[
\sum_{j<N}d(R^jt)=\eta(R^Nt)-\eta(t).
\] For \(t\ge t_0\) the first term is bounded in absolute value by \(\sup_{x\ge X(t_0)+Na}|\eta(B(x))|\), which tends to zero. Thus the sum equals \(-\eta\). Any solution in 3 has these same partial sums up to the remainder \(J(R^Nt)\) tending to zero. Conversely the sum gives \(X=U+J\). This proves all implications and uniqueness.\nobreak\hfill\(\square\)

\textbf{Quantifier issue.} The proof never uses a definable map \((n,t)\mapsto R^nt\). If such a map were available for late time integers, \cite[Proposition 4]{G3} would already give multiplication. Indeed the limits of \(U(R^nt)-U(t)\) as \(t\to\infty\) give \(na\) for each fixed \(n\), uniformly by one formula. Division by \(a\) and adjoining a finite prefix and negatives give \(\mathbb Z_K\). Thus variable iteration is a stronger input than the boundary condition is known to require.

Analyticity and \(B'>0\) make \(H''\) locally Lipschitz at the anchor. Hence \cite[Theorem 3]{G3} gives a constant \(\kappa_0>0\) such that \(|\eta(t)|\le \kappa_0/X(t)\) on a late ray. Thus the error after \(N\) terms in Proposition 3.1 is at most \(\kappa_0/(X(t)+Na)\). A faster estimate uses the fixed definable replacement \[
U_1(t)=\log_K(U(t+1)+q).
\] Since \(X(t+1)=e^{X(t)}-q\), we have \(|\eta(t+1)|\le \kappa_0/X(t+1)=O(e^{-X(t)})\). Consequently \[
U_1(t)-X(t)=\log_K(1+\eta(t+1)e^{-X(t)}).
\] Using \(|\log(1+z)|\le 2|z|\) for \(|z|\le 1/2\), as in \cite[\S~5]{G3}, we obtain \(|U_1-X|\le \kappa_1 e^{-2X}\) on a late ray for some constant \(\kappa_1>0\). For \(d_1=U_1\circ R-U_1-a\) this gives \[
|d_1(R^jt)|\le \kappa_1(1+e^{-2a}) e^{-2X(t)}e^{-2ja}.
\] The series for \(d_1\) is absolutely convergent and its telescoping remainder is at most \(\kappa_1e^{-2X(t)}e^{-2Na}\).

\section{The field presentation without orbit predicates}

Let \(\mathcal M_X\) be \(\mathcal M\) with \(K\) and the additional map \(X:B(I)\to K\). Take as \(\mathcal F\) the ordinary ordered real field expanded by \[
\mathrm{Eq}_C(x,y,z,w)\iff C(x)-C(y)=C(z)-C(w)
\qquad(C=A,B,\quad x,y,z,w\in I)
\] and the compact graph \[
L(x)=B^{-1}(A(x)),\qquad u_{n_0}\le x\le u_{n_0+1},
\] where \(u_n=A^{-1}(n)\), \(v_n=B^{-1}(n)\) and \(n_0\) is a fixed integer with \([n_0,n_0+1]\subset A(I)\cap B(I)\). We name neither orbit. The compact graph is restricted analytic after rescaling. In particular it is already definable in the larger expansion by all restricted analytic functions, though we make no reduction in the reverse direction.

The exponential is definable in \(\mathcal F\). For a fixed pair with \(A\)-difference one, \(\mathrm{Eq}_A\) gives the map \(x\mapsto E_p(x)\) by uniqueness of its output. Explicitly \(\mathrm{Eq}_A(y,x,y_0,x_0)\) with \(A(y_0)-A(x_0)=1\) gives \(y=E_p(x)\). Adding \(p\) yields \(e^x\) on \(I\). For arbitrary \(z\) take \(x,x+z\in I\) and form \(e^{x+z}/e^x\).

\statement{Lemma 4.1 (synchronized periods).} The two relations \(\mathrm{Eq}_A,\mathrm{Eq}_B\) alone, with order and parameters, define the matched pairs \((u_n,v_n)\) for all integers \(n\ge n_0\).

\noindent\emph{Proof.} For \(C=A,B\) form the ordered quotient group \(G_C\) of pairs in \(I^2\) modulo \(\mathrm{Eq}_C\). A pair \((x,y)\) represents \(C(x)-C(y)\). To add differences, translate the two pairs by \(\mathrm{Eq}_C\) so the second starts at the endpoint of the first. This is possible by starting sufficiently far along the ray. Explicitly \([x,y]_C+[y,z]_C=[x,z]_C\), and \([x,y]_C>0\) iff \(x>y\). Every real value has a representative. These identifications with the reals are external and separate for the two groups.

For \(s\in G_B\) and \(x\) sufficiently large let \(x_s\) be the unique point with \(B(x_s)-B(x)=s\). Consider the relation \[
\Pi(s,r)\iff \lim_{x\to\infty}[x_s,x]_A=r,\qquad r\in G_A,
\] where brackets denote a difference class. This is first-order by quantifying over intervals about \(r\) in \(G_A\) and thresholds in \(I\). In external coordinates \(t=B(x)\) the expression is \[
H(t+s)-H(t)=s+P(t+s)-P(t)+o(1).
\] The limit exists exactly when the periodic difference is constant, since every phase can be sampled arbitrarily late. The constant is zero by telescoping and boundedness of \(P\). Thus \(\Pi\) matches equal numerical periods of \(P\) in the two groups.

Since \(P\) is continuous and nonconstant, the periods form a proper closed subgroup containing \(1\), hence equal \(\delta\mathbb Z\) with \(1=m\delta\) for a fixed positive integer \(m\). Take the image of \(\Pi\) under \(m\)-fold addition in both groups. The integer \(m\) may depend on the transition. This is a fixed formula for the given transition and yields precisely the matched integer classes. No index variable is multiplied by a time. Taking nonnegative classes and using the named anchors \(u_{n_0},v_{n_0}\) as origins gives the desired matched pairs.\nobreak\hfill\(\square\)

\statement{Lemma 4.2.} The graph of \(x\mapsto B^{-1}(A(x))\) is definable in \(\mathcal F\) on \([u_{n_0},\infty)\).

\noindent\emph{Proof.} Find \(u_n\le x<u_{n+1}\) by order on the first projection of Lemma 4.1. Obtain \(v_n\) from the matched pair. Solve \(\mathrm{Eq}_A(x,u_n,z,u_{n_0})\) for \(z\in[u_{n_0},u_{n_0+1})\). Then solve \(\mathrm{Eq}_B(y,v_n,L(z),v_{n_0})\) for \(y\). We obtain \(B(y)=n+A(x)-n=A(x)\).\nobreak\hfill\(\square\)

\section{Transfer to the induced field}

\statement{Theorem 5.1.} The subsets of \(K^m\) definable in \(\mathcal M_X\) agree in numerical slope coordinates with the subsets of \(\mathbb R^m\) definable in \(\mathcal F\), for every \(m\).

\noindent\emph{Proof.} In \(\mathcal M_X\) the inverse of the named map sends \(x\in I\) to the time \(B(x)\). Composition with \(H\) gives the time \(A(x)\). This defines the difference relations and the local graph. The field and its exponential are already interpreted.

Conversely represent any time by a pair \((x,y)\in I^2\) with value \(B(x)-B(y)\). Equality is \(\mathrm{Eq}_B\). To add pairs, move the first difference to a sufficiently high starting point, then append the second difference at the resulting endpoint, using \(\mathrm{Eq}_B\) twice. The difference between the final and initial points represents the sum. Positivity is comparison of endpoints. Every finite chain fits on the ray by choosing its initial coordinate large enough.

A point \(x\in I\) can be sent to the code for \(B(x)\) by taking its difference from \(v_{n_0}\) and adding a fixed code of \(n_0\). The code for \(A(x)\) is obtained on \(x\ge u_{n_0}\) by Lemma 4.2. For \(c<x<u_{n_0}\), choose a single integer \(j\) with \(A(c)+j>n_0\). Applying \(E_p\) exactly \(j\) times to \(x\) puts it in that late region. Subtract the coded integer \(j\) from the result. Here \(p\) is a numerical field parameter and \(E_p\) is definable by \S~4. Thus the entire graph of \(H\) is represented, as is the conversion from the code for \(B(x)\) to the numerical point \(x\).

It remains to verify compatibility with the interpreted slope field. Fix \(z\in I\). For a definable coded time germ \(f\) with \(f(0)=0\) from the representative family of \cite[Lemma 1]{G3}, let \(w(\xi)\) be the unique point satisfying \[
B(w(\xi))-B(z)=f(B(z+\xi)-B(z)).
\] This uses only represented times. For numerical \(\xi\) close to zero, \(w(\xi)\) exists by continuity. The numerical limit of \((w(\xi)-z)/\xi\) is \(f'(0)\) by the chain rule and \(B'(z)>0\). Consequently every representative can be sent definably to its numerical slope in \(\mathcal F\). This identifies the quotient with the ordinary field, including the exponential by \cite[Theorem 2]{G3}. Replacing quantified times by pairs and slope classes by these representatives translates every formula.\nobreak\hfill\(\square\)

\textbf{Completion of Theorem A.} If \(\mathsf M\) holds then \(\mathsf X\) holds and the numerical integers are definable already in the structure induced on \(K\) by \(\mathcal M\). Theorem 5.1 gives \(\mathsf Z_{\mathcal F}\). Conversely assume \(\mathsf S\) and \(\mathsf Z_{\mathcal F}\). Theorem 2.2 gives \(X\) on a tail. This suffices on all of \(B(I)\) because one fixed positive integer \(j\) takes the omitted bounded interval into that tail under \(t\mapsto t+j\), since \(B(c)\) is finite. Apply \(z\mapsto\log_K(z+q)\) exactly \(j\) times to \(X(t+j)\). Thus naming \(X\) adds no definable sets. By Theorem 5.1 the structure induced on \(K\) by \(\mathcal M\) defines its numerical integers, and \cite[Proposition 4]{G3} yields \(\mathsf M\).\nobreak\hfill\(\square\)

\section{Numerical primitives and the remaining alternatives}

\statement{Proposition 6.1.} For each \(C\in\{A,B\}\) its numerical derivative \(C'\) is definable in \(\mathcal F\). The following are equivalent for each such choice of \(C\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\mathsf Z_{\mathcal F}\) holds.
\item
  \(C:I\to\mathbb R\) is definable numerically in \(\mathcal F\).
\item
  \(C'\) has an \(\mathcal F\)-definable primitive on \(I\).
\end{enumerate}

In particular, numerical definability of \(A\) and of \(B\) are equivalent in \(\mathcal F\).

\noindent\emph{Proof.} Fix \(x_0\in I\). For each \(z\in I\) the germ \(w_z(\xi)\) determined by \(\mathrm{Eq}_C(w_z(\xi),x_0+\xi,z,x_0)\) exists by local invertibility and satisfies \(w_z(0)=z\). Differentiation gives \[
w_z'(0)=C'(x_0)/C'(z)>0.
\] The left side is definable by a field limit uniformly in \(z\). Use \(C'(x_0)\) as a parameter. Conditions 2 and 3 are equivalent by the mean value theorem and the availability of constants. Under 2 the corresponding projection of Lemma 4.1 maps onto the late numerical integers, giving 1 by a finite adjustment and reflection.

For 1 to 2 we include the coding argument to avoid any uniform choice of orbit indices. Represent points of \(\mathbb Q^2\) by integer tuples with positive denominators, allowing repetitions. Encode each tuple injectively in the positive integers by sending signed integers to even or odd nonnegative codes and iterating the Cantor pairing polynomial, then adding one. These operations are definable under 1. Use a real parameter whose ternary digit in each such position is one precisely for the tuple representing a point \((r,s)\) with \(r\in I\) and \(s<C(r)\), and zero otherwise. The digits are recovered by integer parts of multiples by \(3^n\), available by \S~4. Digits zero and one exclude a tail of twos. The resulting rational set is dense in the open strict subgraph by continuity. In its closure, the largest height over each \(x\in I\) is \(C(x)\), again by continuity. This defines the graph.\nobreak\hfill\(\square\)

Thus the integer question in \(\mathcal F\) can also be posed as an integration problem. It suffices to find a definable primitive of either one of the two already definable functions \(A'\) and \(B'\).

\statement{Proposition 6.2.} Assuming \cite[Theorem A]{HW2}, \(\neg\mathsf Z_{\mathcal F}\) is equivalent to every countable unary \(\mathcal F\)-definable set being nowhere dense.

\noindent\emph{Proof.} The difference relations are relatively closed in the open set \(I^4\) and the bounded graph is compact. Hence the open-core argument of \S~1.1 applies. A countable set has empty interior. Conversely numerical integers yield the dense countable rationals.\nobreak\hfill\(\square\)

\textbf{A comparison with one relation.} Suppose the parameter \(\rho\) corresponding to \(C\) satisfies \(\rho\le1\). Then the real field expanded by all restricted analytic functions and \(\mathrm{Eq}_C\) is o-minimal. Indeed, with \(E_\rho(x)=e^x-\rho\), we have \(E_\rho(x)>x\) for positive \(x\), and its positive orbits escape by absence of a positive fixed point. Extend \(C\) to positive inputs by \(C(E_\rho^{\circ j}(x))-j\) for any sufficiently large fixed local choice of \(j\). The Abel identity makes the local formulas agree and gives positive derivative and analyticity. The extension agrees with \(C\) on \(I\cap(0,\infty)\) and satisfies \(C(E_\rho(x))=C(x)+1\) for every \(x>0\). Apply \cite[Theorem 1.1]{CKP} to the extension restricted to \([1,\infty)\). The part of \(I\) below 1, if present, is covered by a restricted analytic graph since \(C\) extends across \(c\). Thus a single relation, even with \(L\) available, cannot define its infinite discrete orbit in this range. When both parameters are at most one, this contrasts with Lemma 4.1. For comparison, \cite[Corollary 8.4]{CKP} shows that if the two numerical Abel functions are definable on tails in a common o-minimal expansion of the real field, their parameters coincide and the functions differ by a constant. This does not by itself recover matched orbits from the difference relations. Our single-relation argument uses only the stated range \(\rho\le 1\) of \cite[Theorem 1.1]{CKP}. We do not invoke the extension to \(\rho>1\) discussed in \cite[Remark 1.3]{CKP}.

\textbf{Comparison with sequence criteria.} Results on fast sequences \cite{FM} and cofinal iteration sequences \cite{MT} impose growth relative to the base structure. In the present language \(\mathrm{Eq}_B\) already defines the map \(x\mapsto B^{-1}(2B(x))\) on a tail using parameters. Indeed, fix \(z\in I\) and a pair \((z_1,z_2)\in I^2\) with \(B(z_1)-B(z_2)=B(z)\), possible because \(B(I)\) is a right ray. Then \[
[y,x]_B=[x,z]_B+[z_1,z_2]_B
\] is equivalent to \(B(y)=2B(x)\). For all sufficiently large \(x\) this determines a unique \(y\in I\), even if \(0\notin B(I)\). The resulting map dominates each fixed iterate of \(E_q\) by comparing their \(B\)-values. To compare the single orbit \((v_n)\) with \cite{FM} and \cite{MT}, use the smaller base expanded by \(\mathrm{Eq}_B\) alone. For \(q\le1\) its o-minimality follows from the preceding paragraph. Even there the iterates of \(E_q\) are not cofinal among definable unary functions. Moreover \(f(x)=B^{-1}(2B(x))\) satisfies \[
\frac{f(v_n)}{v_{n+1}}=\frac{v_{2n}}{v_{n+1}}\ge\frac{e^{v_{n+1}}-q}{v_{n+1}}\longrightarrow\infty
\] for sufficiently large \(n\), since \(2n\ge n+2\). This violates the fast sequence hypothesis of \cite{FM}. The failures of these hypotheses give no conclusion about d-minimality. Independently, a definable somewhere dense image of a finite power of a closed discrete set would give numerical integers by \cite{Hi}. Lemma 4.1 provides discrete sets but supplies no such image.

\textbf{Logical alternatives.} Theorem A gives the following table. No row is claimed to be realized.

\begin{center}
\small
\begin{tabular}{@{}cccc@{}}
\toprule
Solution of (1.1) & Integers in \(\mathcal F\) & Exact recovery & Time multiplication \\
\midrule
No & No & No & No \\
No & Yes & No & No \\
Yes & No & Yes & No \\
Yes & Yes & Yes & Yes \\
\bottomrule
\end{tabular}
\end{center}

In the third row all definable solutions agree with \(X\) up to constants on a tail. In the fourth a nonconstant periodic error is available. When no solution exists, Theorem A alone leaves the second column undecided. It remains open whether every analytic transition with \(p\ne q\) admits a solution and whether every such field presentation defines the integers. The conjunction of the two universal statements is equivalent to existence of a nontrivial definable eventually invariant set for every transition, hence to an affirmative answer. Failure of either statement for one pair would settle it negatively.

\clearpage
\begingroup
\small
\raggedright

\endgroup

\section*{AI assistance}
\small
ChatGPT 6.3 Astra developed and checked the arguments, investigated prior work, and drafted and revised the paper. It also prepared the separate manuscript from an earlier joint draft and checked the final typesetting. Claude Opus 5.6 and Gemini 3.1 Pro provided AI reviews of the joint draft and the separate manuscript, including checks of proofs, references and presentation. Claude Opus 5.6 proposed the continuity-point observation, the numerical primitive and countable-set criteria, the single-coordinate comparison and the comparisons with difference rigidity and fast sequences. Both reviewers suggested clarifications of hypotheses and definitions.

\begin{thebibliography}{99}
\bibitem{CKP}
A. Chernikov, E. Kaplan and A. Padgett, \emph{A transexponential o-minimal structure}, \href{https://arxiv.org/abs/2612.33644v1}{arXiv:2612.33644v1} (2026).

\bibitem{FM}
H. Friedman and C. Miller, \emph{Expansions of o-minimal structures by fast sequences}, J. Symbolic Logic 70 (2005), 410--418. \href{https://doi.org/10.2178/jsl/1120224720}{doi:\nolinkurl{10.2178/jsl/1120224720}}.

\bibitem{Hi}
P. Hieronymi, \emph{Defining the set of integers in expansions of the real field by a closed discrete set}, Proc. Amer. Math. Soc. 138 (2010), 2163--2168. \href{https://doi.org/10.1090/S0002-9939-10-10268-8}{doi:\nolinkurl{10.1090/S0002-9939-10-10268-8}}.

\bibitem{HW2}
P. Hieronymi and E. Walsberg, \emph{A proof of Miller's conjecture}, \href{https://arxiv.org/abs/2612.28259v1}{arXiv:2612.28259v1} (2026).

\bibitem{J}
J. Justus, \emph{A Phase Law for Mixed-Base Tetration: Logarithmic Tails, Cocycle Structure, and Singular Asymptotics}, \href{https://doi.org/10.5281/zenodo.21346804}{doi:\nolinkurl{10.5281/zenodo.21346804}} (2026).

\bibitem{G2}
E. Kato, \href{https://hexagonmath.org/2612.10576}{\emph{Beyond the halving scale of exponential Abel transitions}}, Hexagon 2612.10576 (2026).

\bibitem{T}
E. Kato, \href{https://hexagonmath.org/2612.08229}{\emph{Change of base in tetration defines the integers}}, Hexagon 2612.08229 (2026).

\bibitem{G6}
E. Kato, \href{https://hexagonmath.org/2612.12010}{\emph{Definable families of slopes and centralizers of Abel time changes}}, Hexagon 2612.12010 (2026).

\bibitem{C}
E. Kato, \href{https://hexagonmath.org/2612.10176}{\emph{Defining the Integers from Pairs of Individually O-Minimal Iteration Structures}}, Hexagon 2612.10176 (2026).

\bibitem{G3}
E. Kato, \href{https://hexagonmath.org/2612.10843}{\emph{Interpreting the real exponential field and recovering parameters from Abel transitions}}, Hexagon 2612.10843 (2026).

\bibitem{G}
E. Kato, \href{https://hexagonmath.org/2612.10405}{\emph{Scales of exponential Abel transitions: Uniform recovery of the unit and criteria for multiplication}}, Hexagon 2612.10405 (2026).

\bibitem{R3}
E. Kato, \href{https://hexagonmath.org/2612.12050}{\emph{Two exponential maps determine the scale of Abel differences}}, Hexagon 2612.12050 (2026).

\bibitem{MT}
C. Miller and J. Tyne, \emph{Expansions of o-minimal structures by iteration sequences}, Notre Dame J. Formal Logic 47 (2006), 93--99. \href{https://doi.org/10.1305/ndjfl/1143468314}{doi:\nolinkurl{10.1305/ndjfl/1143468314}}.
\end{thebibliography}
\end{document}